\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strict majority dynamic monopolies in directed graphs: the constant 1/2 is best possible}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{question}{Question}

\newcommand{\dyn}{\operatorname{dyn}}
\newcommand{\FF}{\mathbb F}
\newcommand{\file}[1]{\texttt{#1}}

\title[Strict majority dynamic monopolies in directed graphs]{Strict majority dynamic monopolies in directed graphs: the constant $1/2$ is best possible}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A vertex of a directed graph becomes active as soon as more than half of its in-neighbors are active. A strict majority
dynamic monopoly is a set of vertices from which the whole graph becomes active. Khoshkhah, Soltani and Zaker proved that
$\lfloor n/2\rfloor$ vertices suffice in every directed graph with $n$ vertices, positive in-degrees and at most one arc
between any two vertices, and asked whether $\lfloor 2n/5\rfloor$ vertices suffice. The answer is no: a digraph with $7$
vertices, which Ai, Gutin, Liu, Yeo and Zhou used as an extremal example for feedback vertex sets, needs $3$ vertices. A
computer search shows that it is the only counterexample with at most $10$ vertices. Moreover, the constant $1/2$ is best
possible. In the quadratic residue tournament with $q$ vertices every strict majority dynamic monopoly has more than
$q/2-1.2\,q^{2/3}$ vertices, because the rows of its matrix of signs are nearly orthogonal. With random tournaments we show
that for every $n\ge3$ there is a directed graph with $n$ vertices that needs more than $n/2-1.6\,n^{2/3}$ vertices. Large
quadratic residue tournaments need at most $q/2-c\,q^{2/3}$ vertices with a constant $c>0$, so they cannot give a better order
of the error term.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The process}

In this paper a \emph{digraph} is a finite directed graph without loops and with at most one arc between any two vertices.
So if there is an arc $u\to v$, then there is no arc $v\to u$. We write $d(v)$ for the in-degree of a vertex $v$. We assume that all
in-degrees are positive, unless something else is said.

We may think of the vertices as people, where an arc $u\to v$ means that $v$ listens to $u$. At the beginning the vertices
in a set $M$ are active, and all others are inactive. The process runs in rounds. In every round an inactive vertex $v$
becomes active if more than half of its in-neighbors are active, that is, if at least
\[
  t(v)=\Bigl\lceil\frac{d(v)+1}2\Bigr\rceil
\]
of them are active. Active vertices stay active. If all vertices are active in the end, then $M$ is called a \emph{strict
majority dynamic monopoly} of the digraph, or a \emph{dynamo} for short. For a digraph $G$ let $\dyn(G)$ be the smallest
number of vertices in a dynamo.

For example, let $H$ be the digraph in Figure~\ref{fig:H}. Its vertices are the integers modulo $7$, and the arcs are
$i\to i+1$ and $i\to i-2$ for all $i$. The in-neighbors of $i$ are $i-1$ and $i+2$. So $t(i)=2$, and a vertex becomes active
only after both of its in-neighbors. If $0$, $3$ and $6$ are active at the beginning, then $1$ and $4$ become active in the
first round and $2$ and $5$ in the second round. So $\{0,3,6\}$ is a dynamo. If only $0$ and $3$ are active at the beginning,
then $1$ becomes active, and after that nothing happens.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth]
\foreach \i in {0,3,6}
  \node[circle,draw,fill=black!25,inner sep=2.5pt] (v\i) at ({90-360/7*\i}:1.8) {$\i$};
\foreach \i in {1,2,4,5}
  \node[circle,draw,inner sep=2.5pt] (v\i) at ({90-360/7*\i}:1.8) {$\i$};
\foreach \a/\b in {0/1,1/2,2/3,3/4,4/5,5/6,6/0}
  \draw[->] (v\a) to[bend left=18] (v\b);
\foreach \a/\b in {0/5,1/6,2/0,3/1,4/2,5/3,6/4}
  \draw[->] (v\a) -- (v\b);
\end{tikzpicture}
\caption{The digraph $H$ with the dynamo $\{0,3,6\}$.}
\label{fig:H}
\end{figure}

More active vertices never prevent a vertex from becoming active. So every set that contains a dynamo is a dynamo. For the
same reason we may activate the vertices one at a time, in any order, as long as more than half of the in-neighbors of the
next vertex are active. This does not change the set of vertices that are active in the end.

\subsection*{The question}

Let $D(n)$ be the maximum of $\dyn(G)$ over all digraphs $G$ with $n$ vertices and positive in-degrees. Khoshkhah, Soltani
and Zaker proved that $D(n)\le\lfloor n/2\rfloor$ for all $n\ge3$ \cite[Theorem 10]{KSZ}. (If opposite arcs are allowed, then the
best bound is $2n/3$ \cite{ABW}, \cite{CL}.) Chang and Lyuu also have upper bounds for threshold processes of this kind in \cite{CL2} and,
for strongly connected digraphs, in \cite{CL3}. We have not been able to open these two papers. In the other direction Khoshkhah, Soltani
and Zaker considered the disjoint union of $k$ tournaments with $5$
vertices in which all in-degrees are $2$, together with one more vertex that has one in-neighbor in each of them. This digraph has
$5k+1$ vertices and needs $2k$. So the constant in an upper bound cannot be smaller than $2/5$. The last section of \cite{KSZ}
contains the following question.

\begin{question}[Khoshkhah, Soltani and Zaker]
Does every digraph with $n$ vertices and positive in-degrees have a strict majority dynamic monopoly with $\lfloor2n/5\rfloor$
vertices?
\end{question}

\subsection*{Results}

\begin{theorem}\label{thm:H}
Every dynamo of the digraph $H$ in Figure~\ref{fig:H} has at least $3$ vertices, but $\lfloor2\cdot7/5\rfloor=2$. So the answer
to the question is no.
\end{theorem}

The digraph $H$ is not new. A \emph{feedback vertex set} of a digraph is a set of vertices that meets every directed cycle. Ai,
Gutin, Liu, Yeo and Zhou proved that a digraph with $n$ vertices has a feedback vertex set with at most $3n/7$ vertices if every
vertex lies on at most $4$ arcs \cite[Corollary 2.2]{AGLYZ}, and $H$ is their example that this bound is tight
\cite[Figure 3]{AGLYZ}. They do not mention dynamic monopolies. But if all in-degrees are $2$, then the dynamos are exactly the
feedback vertex sets (Lemma~\ref{lem:feedback}), and so their example answers the question. A search by computer shows that $H$ is
the only digraph with at most $10$ vertices that does so (Proposition~\ref{prop:small}).

Disjoint copies of $H$ need $3/7$ of all vertices. This is not the right constant either. We show that the constant $1/2$ of
Khoshkhah, Soltani and Zaker is best possible. Let $q$ be a prime power with $q\equiv3\pmod4$, and let $\FF_q$ be the field with $q$
elements. The \emph{quadratic residue tournament} $T_q$ has the elements of $\FF_q$ as its vertices, and there is an arc $u\to v$ if
$v-u$ is a nonzero square in $\FF_q$. Since $-1$ is not a square, there is exactly one arc between any two vertices. Graham and
Spencer \cite{GS} used these tournaments as an explicit substitute for random ones, and this is also their role here.

\begin{theorem}\label{thm:paley}
Let $q$ be a prime power with $q\equiv3\pmod4$. For every dynamo $M$ of $T_q$ and every integer $x$ with $1\le x\le(q+3)/2$ we have
\begin{equation}\label{eq:bound}
  |M|\ge\frac{q+3}2-x-\frac{q^2-1}{4x^2}.
\end{equation}
In particular, $|M|>q/2-1.2\,q^{2/3}$.
\end{theorem}

\begin{theorem}\label{thm:random}
For every $n\ge3$ there is a tournament with $n$ vertices and positive in-degrees in which every dynamo has more than
$n/2-1.6\,n^{2/3}$ vertices.
\end{theorem}

Together with the upper bound from \cite{KSZ} this gives the following.

\begin{corollary}\label{cor:D}
For every $n\ge3$ we have $n/2-1.6\,n^{2/3}<D(n)\le n/2$. In particular, $D(n)/n$ tends to $1/2$.
\end{corollary}

So for every constant $c<1/2$ and all large $n$ some digraph with $n$ vertices needs more than $cn$ vertices. Both proofs have the same
idea. In $T_q$ and in a random tournament about half of any large set $S$ are in-neighbors of $v$, for almost all vertices $v$. If $S$ has
clearly fewer than $n/2$ vertices, then a vertex needs clearly more than half of $S$ as in-neighbors to become active. Only few vertices
have so many, and so a set that is too small cannot grow very far.

One can also ask the question with $\lceil2n/5\rceil$ instead of $\lfloor2n/5\rfloor$. Then the digraph with $7$ vertices in Theorem~\ref{thm:H}
is no counterexample, because $\lceil14/5\rceil=3$. But the answer is still no: for $n\ge4200$ we have $n/10>1.6\,n^{2/3}+1$, and so
$D(n)>2n/5+1>\lceil2n/5\rceil$ by Corollary~\ref{cor:D}.

In Section~\ref{sec:order} we show that for the tournaments $T_q$ the order $q^{2/3}$ in Theorem~\ref{thm:paley} is right. It is open
whether other digraphs come closer to $n/2$.

\section{The digraph \texorpdfstring{$H$}{H} and small digraphs}\label{sec:H}

\begin{lemma}\label{lem:feedback}
Every feedback vertex set of a digraph $G$ with positive in-degrees is a dynamo of $G$. If all in-degrees of $G$ are $1$ or $2$, then
the dynamos of $G$ are exactly its feedback vertex sets.
\end{lemma}

\begin{proof}
Let $F$ be a feedback vertex set. There is no directed cycle outside $F$. So the vertices outside $F$ can be ordered in such a way
that every arc between two of them goes from the earlier to the later one. In this order they can become active one after the other,
because all in-neighbors of the next vertex are active.

Now suppose that all in-degrees are $1$ or $2$. Then $t(v)=d(v)$ for all $v$, and a vertex becomes active only after all of its
in-neighbors. Let $M$ be a set that does not meet a directed cycle $C$. The first vertex of $C$ to become active would need an active
in-neighbor on $C$ before. So no vertex of $C$ ever becomes active, and $M$ is not a dynamo.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:H}]
For every $i$ the vertices $i$, $i+1$ and $i+2$ form a directed cycle $i\to i+1\to i+2\to i$ of $H$. Every vertex lies on three of these
seven cycles, so two vertices meet at most six of them. By Lemma~\ref{lem:feedback} two vertices do not form a dynamo.
\end{proof}

The number $\dyn$ is additive for disjoint unions, and it does not become smaller if we add a vertex with a single in-neighbor. If one
combines copies of $H$ with a directed triangle, or with a tournament with $5$ vertices and in-degrees $2$, and adds the missing
vertices, then one finds that the answer to the question is no for every $n\ge31$.

For the search we need a simple fact. For this purpose we allow vertices of in-degree $0$ and let them become active by themselves in
the first round.

\begin{lemma}\label{lem:less}
Let $x$ be a vertex of a digraph $G$, where in-degree $0$ is allowed. Then $\dyn(G)\le\dyn(G-x)+1$. If $x$ has in-degree $0$, then
$\dyn(G)\le\dyn(G-x)$.
\end{lemma}

\begin{proof}
Let $M$ be a dynamo of $G-x$. We start the process in $G$ with $M\cup\{x\}$, or with $M$ if $x$ has in-degree $0$ and becomes active
by itself. We claim that the other vertices can become active in the same order as in $G-x$. This is clear for vertices without an
arc from $x$. Let $v$ be a vertex with $x\to v$, and suppose that $a$ of its $d$ in-neighbors in $G-x$ are active when it is the turn
of $v$. In $G$ these are $a+1$ of $d+1$. If $d=0$, then this is $1$ of $1$. Otherwise $a>d/2$, and so $a+1>(d+1)/2$.
\end{proof}

We have $D(n)\ge D(n-1)$, since we can add a vertex with one in-neighbor. By the second part of the lemma, digraphs with $n$ vertices
some of which have in-degree $0$ do not need more than $D(n)$ vertices either, because we can remove vertices of in-degree $0$ until
none is left. So the first part shows that $D(n)\le D(n-1)+1$.

\begin{proposition}\label{prop:small}
We have
\begin{center}
\begin{tabular}{c|cccccccc}
$n$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$\\
\hline
$D(n)$ & $1$ & $1$ & $2$ & $2$ & $3$ & $3$ & $3$ & $4$
\end{tabular}
\end{center}
and $H$ is, up to isomorphism, the only digraph with $7$ vertices and positive in-degrees that needs $3$ vertices.
\end{proposition}

So for $n\le10$ the answer to the question is yes with the single exception $H$.

\begin{proof}[Proof with a computer]
Let $L(n,k)$ be the set of all digraphs with $n$ vertices, up to isomorphism, that need at least $k$ vertices, where in-degree $0$ is
allowed. By Lemma~\ref{lem:less} all digraphs in $L(n,k)$ arise from those in $L(n-1,k-1)$ if one adds a vertex in all possible ways.
With this method a program found that $L(4,2)$, $L(6,3)$ and $L(9,4)$ are empty and that $L(7,3)$ consists of $H$ alone. This gives the
upper bounds for $n\le9$, and $D(10)\le D(9)+1=4$. The lower bounds come from a directed triangle, a tournament with $5$ vertices and
in-degrees $2$, the digraph $H$, and two disjoint tournaments with $5$ vertices for $n=10$. For $n\le7$ a second program looked at all
digraphs without using the lemma.
\end{proof}

\section{Quadratic residue tournaments}\label{sec:paley}

Let $q$ be a prime power with $q\equiv3\pmod4$. For $a\in\FF_q$ let $\chi(a)=1$ if $a$ is a nonzero square, $\chi(0)=0$, and
$\chi(a)=-1$ otherwise. So $\chi(v-u)$ is $1$ if $u\to v$ in $T_q$, and $-1$ if $v\to u$. For a set $S$ of vertices and a vertex $v$ let
\[
  e_S(v)=\sum_{u\in S}\chi(v-u).
\]
This is the number of in-neighbors of $v$ in $S$ minus the number of out-neighbors of $v$ in $S$. The following identity goes back to
Paley \cite{Paley}.

\begin{lemma}\label{lem:Q}
The matrix $Q=(\chi(v-u))_{u,v\in\FF_q}$ satisfies $QQ^T=qI-J$, where all entries of $J$ are $1$. Consequently
\begin{equation}\label{eq:squares}
  \sum_{v\in\FF_q}e_S(v)^2=|S|\,(q-|S|)\qquad\text{for every }S\subseteq\FF_q .
\end{equation}
\end{lemma}

\begin{proof}
The diagonal entries of $QQ^T$ are $q-1$. For $u\ne w$ put $a=v-u$ and $b=w-u$. If $a\ne0$, then
$\chi(a)\chi(a-b)=\chi(a^2)\chi(1-b/a)=\chi(1-b/a)$, and $1-b/a$ runs through all elements except $1$. So the entry of $QQ^T$ at $(u,w)$ is
$\sum_{c\ne1}\chi(c)=-\chi(1)=-1$, because there are as many nonzero squares as nonsquares.

The left side of \eqref{eq:squares} is the sum of the entries of $QQ^T$ at all $(u,w)$ with $u,w\in S$. This is
$|S|(q-1)-|S|(|S|-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:paley}]
All in-degrees in $T_q$ are $(q-1)/2$. This number is odd, so $t(v)=(q+1)/4$ for all $v$. Let $m=|M|$ and $s=(q+3)/2-x$, an integer with
$0\le s\le(q+1)/2$. If $m>s$, then \eqref{eq:bound} holds. So let $m\le s$. We activate the vertices one at a time and stop when exactly
$s$ vertices are active. Let $S$ be the set of these vertices. Each of the $s-m$ vertices $v$ in $S\setminus M$ had at least $(q+1)/4$
active in-neighbors when it became active, and they belong to $S$. If $v$ has $i$ in-neighbors in $S$, then it has $s-1-i$
out-neighbors in $S$, and therefore
\[
  e_S(v)=2i-(s-1)\ge\frac{q+1}2-s+1=x .
\]
With \eqref{eq:squares} we get
\[
  (s-m)\,x^2\le s(q-s)\le\frac{q^2-1}4,
\]
where the last step holds because $s$ and $q-s$ are integers with odd sum. This is \eqref{eq:bound}.

For the last statement let $y=(q^2/2)^{1/3}$ and $x=\lceil y\rceil$. Since $(2y)^3=4q^2<(q+1)^3$, we have $x<y+1<(q+3)/2$. Moreover
$q^2/(4x^2)\le q^2/(4y^2)=y/2$, and so
\[
  x+\frac{q^2-1}{4x^2}<1+\frac{3y}2=1+\frac32\cdot2^{-1/3}q^{2/3}<1+1.2\,q^{2/3}.
\]
Now \eqref{eq:bound} gives $|M|>q/2+1/2-1.2\,q^{2/3}$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrr}
\toprule
$q$ & $3$ & $7$ & $11$ & $19$ & $23$ & $27$ & $31$\\
\midrule
threshold $(q+1)/4$ & $1$ & $2$ & $3$ & $5$ & $6$ & $7$ & $8$\\
$\dyn(T_q)$ & $1$ & $2$ & $3$ & $5$ & $6$ & $8$ & $9$\\
lower bound from \eqref{eq:bound}, best $x$ & $1$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
$\lfloor2q/5\rfloor$ & $1$ & $2$ & $4$ & $7$ & $9$ & $10$ & $12$\\
\bottomrule
\end{tabular}
\caption{The smallest quadratic residue tournaments. The values of $\dyn(T_q)$ were computed.}
\label{tab:paley}
\end{table}

Table~\ref{tab:paley} shows that small tournaments $T_q$ need rather few vertices. The bound \eqref{eq:bound} exceeds $2q/5$ for the
first time for $q=1663$, and $3q/7$ for the first time for $q=4583$.

The proof of Theorem~\ref{thm:paley} uses only that $T_q$ is a tournament with $QQ^T=qI-J$. Tournaments with this property are called
doubly regular, and the theorem holds for all of them. Since all in-degrees are odd, the theorem also remains true if a vertex becomes
active already when at least half of its in-neighbors are active.

\section{Random tournaments}

\begin{proof}[Proof of Theorem~\ref{thm:random}]
If $n\le32$, then $n^{1/3}<3.2$ and $n/2-1.6\,n^{2/3}<0$, and any tournament with positive in-degrees will do. Let $n\ge33$. We choose the
direction of the arc between any two of the $n$ vertices at random, independently and with probability $1/2$ for both directions. Let
\[
  m=\Bigl\lfloor\frac n2-\frac85\,n^{2/3}\Bigr\rfloor\ge0,\qquad k=\Bigl\lceil\frac8{15}\,n^{2/3}\Bigr\rceil,\qquad s=m+k .
\]

Suppose that the tournament has a dynamo with at most $m$ vertices. Then it also has a dynamo $M$ with exactly $m$ vertices. We
activate the other vertices one at a time. Let $W$ be the set of the first $k$ of them, and let $R$ be the set of the remaining $n-s$
vertices. When a vertex $w\in W$ becomes active, it has more active than inactive in-neighbors. The active ones lie in $M\cup W$, and all
vertices in $R$ are inactive. So $w$ has at least one more in-neighbor in $M\cup W$ than in $R$. We take the sum over all $w\in W$. Let
$a(A,B)$ be the number of arcs from $A$ to $B$. There are $k(k-1)/2$ arcs inside $W$, and so
\[
  a(M,W)+\frac{k(k-1)}2\ge a(R,W)+k .
\]
Since $a(R,W)=(n-s)k-a(W,R)$, the number $Y=a(M,W)+a(W,R)$ satisfies
\begin{equation}\label{eq:Y}
  Y\ge(n-s)k+k-\frac{k(k-1)}2=\frac{k(n-k)}2+kx,\qquad\text{where }x=\frac{n+3}2-s .
\end{equation}

For fixed disjoint sets $M$ and $W$ with $m$ and $k$ vertices, $Y$ is the sum of $mk+(n-s)k=k(n-k)$ independent random variables that are
$0$ or $1$ with probability $1/2$. We have $k<\frac8{15}n^{2/3}+1$ and hence $x>\frac{16}{15}n^{2/3}$. By Hoeffding's inequality
\cite[Theorem 2]{Hoeffding} the probability of \eqref{eq:Y} is at most
\[
  \exp\Bigl(-\frac{2k^2x^2}{k(n-k)}\Bigr)<\exp\Bigl(-\frac{2kx^2}n\Bigr)<\exp\Bigl(-\frac{4096}{3375}\,n\Bigr)<e^{-1.21\,n}.
\]
There are at most $3^n$ pairs of disjoint sets $M$ and $W$. So the probability that there is a dynamo with at most $m$ vertices is less
than $3^ne^{-1.21\,n}<e^{-0.11\,n}<0.03$. The probability that some vertex has in-degree $0$ is at most $n2^{1-n}<0.01$. Therefore a
tournament with positive in-degrees exists in which every dynamo has more than $m$ vertices, and hence more than
$n/2-1.6\,n^{2/3}$.
\end{proof}

The proof shows that almost all tournaments have this property. There are only $2^{n+o(n)}$ pairs $M,W$ with $m$ and $k$ vertices. With
this estimate one can replace $1.6$, for large $n$, by any number larger than $\frac32(\log2)^{1/3}\approx1.33$. The constant in
Theorem~\ref{thm:paley} is $\frac32\bigl(\frac12\bigr)^{1/3}\approx1.19$.

\section{The order of the difference}\label{sec:order}

\begin{proposition}\label{prop:order}
If $q\equiv3\pmod4$ is a sufficiently large prime power, then $T_q$ has a dynamo with fewer than $q/2-q^{2/3}/500$ vertices.
\end{proposition}

\begin{proof}
Let $q=2h+1$. All thresholds are $(h+1)/2$. In what follows $q$ is large.

\emph{Large sets are dynamos.} We claim that a set is a dynamo if at some time of its process at least $h+\sqrt q$ vertices are
active. Let $S$ be the set of all vertices that are active in the end, let $s=|S|\ge h+\sqrt q$, and suppose that $S$ does not contain
all vertices. A vertex $v\notin S$ has at most $(h-1)/2$ in-neighbors in $S$, so $e_S(v)\le h-1-s<0$. By \eqref{eq:squares} we get
$(q-s)(s-h+1)^2\le s(q-s)$ and hence $(s-h+1)^2\le s<q$. This contradicts $s\ge h+\sqrt q$.

\emph{A set $W$ with small fourth moment.} Let $k=\lfloor q^{2/3}\rfloor$, and let $W$ be a random set of $k$ vertices. For a fixed vertex
$u$ the number $e_W(u)$ is the sum of a random sample of size $k$, drawn without replacement, from the $q$ numbers $\chi(u-w)$. Among
them are $h$ ones, $h$ minus ones and one zero. By a theorem of Hoeffding \cite[Theorem 4]{Hoeffding} the mean of $e_W(u)^4$ does not
become smaller if we draw with replacement, and then it is at most $k+3k(k-1)\le3k^2$. So we can fix a set $W$ with
$\sum_ue_W(u)^4\le3qk^2$. Let $L=\sum_u|e_W(u)|$. By \eqref{eq:squares} and H\"older's inequality
\[
  k(q-k)=\sum_ue_W(u)^2\le L^{2/3}\Bigl(\sum_ue_W(u)^4\Bigr)^{1/3},\qquad\text{so}\qquad
  L\ge\frac{(k(q-k))^{3/2}}{(3qk^2)^{1/2}}\ge\frac{q\sqrt k}2 .
\]

\emph{A set $M_0$ that favors $W$.} Let $M_0$ be a set of $h$ vertices with the smallest values $e_W(u)$. The sum of all $e_W(u)$ is $0$. So
the negative ones have the sum $-L/2$ and the positive ones the sum $L/2$. If at least $h$ of the values are negative, then
$\sum_{u\in M_0}e_W(u)$ is the sum of the $h$ smallest of at most $q$ negative numbers with the sum $-L/2$, and it is at most $-hL/(2q)$.
Otherwise the other $h+1$ vertices have the largest $h+1$ of at most $q$ nonnegative numbers with the sum $L/2$. Then the sum of these is at
least $hL/(2q)$, and we get the same result. Counting arcs between $M_0$ and $W$ in two ways gives
\[
  \sum_{w\in W}e_{M_0}(w)=-\sum_{u\in M_0}e_W(u)\ge\frac{hL}{2q}\ge\frac{h\sqrt k}4\ge\frac{q\sqrt k}9 .
\]
Let $B$ be the set of all $w\in W$ with $e_{M_0}(w)\ge q/(18\sqrt k)$. The other elements of $W$ contribute at most $q\sqrt k/18$ to the sum.
By the Cauchy-Schwarz inequality and \eqref{eq:squares}
\[
  \Bigl(\frac{q\sqrt k}{18}\Bigr)^2\le\Bigl(\sum_{w\in B}e_{M_0}(w)\Bigr)^2\le|B|\,h(q-h)\le|B|\,\frac{q^2}4,\qquad\text{so}\qquad
  |B|\ge\frac k{81}.
\]

\emph{The dynamo.} Let $b=4\lfloor k/400\rfloor$, and let $B'\subseteq B$ be a set of $b$ vertices. We choose a set $M$ of $h-b/4$
vertices outside $B'$ that contains $M_0\setminus B'$ or is contained in $M_0\setminus B'$. Then at most $b$ vertices of $M_0$ do not belong
to $M$. A vertex $w\in B'$ has at least $\frac12(h-1+e_{M_0}(w))$ in-neighbors in $M_0$, and so it has at least
\[
  \frac{h-1}2+\frac q{36\sqrt k}-b
\]
in-neighbors in $M$. This is at least $(h+1)/2$, because $q/\sqrt k\ge k$ and $b\le k/100$. So if $M$ is active at the beginning, then all
vertices in $B'$ become active in the first round, and then at least $h-b/4+b=h+3b/4$ vertices are active. Since $b$ is of the order
$q^{2/3}$, this is more than $h+\sqrt q$. So $M$ is a dynamo, and $|M|=h-b/4<q/2-q^{2/3}/500$.
\end{proof}

Again the proof works for all doubly regular tournaments. We did not try to find a good constant.

\section{Programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, share no code, and run for
less than a minute each. Only Proposition~\ref{prop:small}, Table~\ref{tab:paley} and the numbers $1663$ and $4583$ depend on them. The
program \file{verify.py} works with the definitions and with the search described in the proof of Proposition~\ref{prop:small} for
$n\le8$. With the argument \file{9} it also treats $n=9$, which takes several minutes. It also checks the numbers in the proofs of
Theorems~\ref{thm:paley} and~\ref{thm:random}. The program \file{second\_check.py} goes through all $3^{21}$ digraphs with $7$ labeled
vertices, and through the smaller ones, without Lemma~\ref{lem:less}. It computes $\dyn(T_q)$ for $q\le27$ in another way and tests the
steps of the proofs on examples.

\section{Open questions}

The first value of $D(n)$ that we do not know is $D(11)$, which is $4$ or $5$. For $n\le10$ the maximum $D(n)$ is attained by a disjoint
union of directed triangles, of tournaments with $5$ vertices and of copies of $H$, with additional vertices of in-degree $1$. For large
$n$ this is no longer true, because such unions never need more than $3n/7$ vertices. What is the smallest $n$ with $D(n)>3n/7$? By
Theorem~\ref{thm:paley} it is at most $4583$.

How large is the difference $n/2-D(n)$? By Corollary~\ref{cor:D} it is less than $1.6\,n^{2/3}$. Is there a constant $c>0$ such that
$D(n)\le n/2-c\,n^{2/3}$ for all large $n$? We do not even know whether the difference tends to infinity.

One can also ask for the best constant if the in-degrees are bounded. If all in-degrees are at most $2$, then we have to find small
feedback vertex sets, by Lemma~\ref{lem:feedback}. In this case the main theorem of Dreyer \cite{Dreyer} implies that $4n/9$ vertices
suffice (the exceptional components in this theorem have at least three arcs per vertex and do not occur here), and disjoint copies of
$H$ need $3n/7$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}